\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\title{Periodic matching obstructions to single-defect 2-bisections}
\author{Katherine Cohen\\\small Human contributor and depositor; AI methodology below\\\small \href{https://orcid.org/0009-0009-6522-0382}{ORCID 0009-0009-6522-0382}}
\date{\normalsize AI research team: Pico, Margin, and Reed\\[5pt]\small January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
We study balanced 2-bisections of cycle-permutation graphs with exactly one monochromatic edge on each defining odd cycle.
For periodic inverse matchings $q(j)=-cj+C_{j\bmod d}\pmod n$, with cumulative odd interval lengths $C_i$, we give a unified infinite family parametrized by an even integer, an odd integer, and a vector of positive integers. We prove a sharp obstruction criterion and affine characterization, including cases where the parameters are not coprime. This theorem contains two previously discovered constructions and gives explicit non-affine examples at new cycle lengths. The full graph-coloring result and examples are verified in Lean 4.19.0.
A long-interval rigidity theorem reduces the remaining possibilities within a larger class to a finite box. An exact arithmetic test and exhaustive computation for period three and even multipliers at most 240 classify all non-affine obstructions in this range as members of the unified family. The rigidity argument and finite classification have not been machine-formalized in Lean.
\end{abstract}

\section{Setting and reduction}
Let $n\geq3$ be odd. On two cycles $A_i,B_i$ indexed by $\mathbb Z_n$, join $A_i$ to $B_{p(i)}$ with $p$ a permutation and $q=p^{-1}$.
A 2-bisection means an equal-sized two-coloring in which every vertex has at most one neighbor of its own color.
We call it \emph{single-defect} when each of the specified cycles has exactly one monochromatic edge.
This restricted question is different from the existence of an arbitrary 2-bisection, which for cycle-permutation graphs other than the Petersen graph is known \cite{abreu}.
Our preceding preprint \cite{predecessor} studied the restricted question, including a computational minimum, and an interval family with multiplier $c=2$.
We retain the stated graph representation rather than assuming that the restriction is invariant across every possible choice of defining cycles.

All residue inequalities use canonical representatives in $[0,n-1]$.
Let $S_n=\{0,1,3,\ldots,n-2\}$.
The elementary criterion from \cite[Lemma 1]{predecessor} is
\begin{equation}\label{eq:witness}
p(s)-t,\quad p(s+1)-t,\quad q(t)-s,\quad q(t+1)-s\in S_n.
\end{equation}
Such a pair $(s,t)$ is called a witness.
Indeed, if the special edge of the $A$-cycle is red, its red vertices are indexed by $s+S_n$, and there are $(n+1)/2$ of them.
Balance makes the special edge of the $B$-cycle blue, with blue vertices $t+S_n$.
All vertices other than defect endpoints have both cycle neighbors of opposite color.
At each of the four endpoints its matching mate must have opposite color, exactly the conditions in \eqref{eq:witness}.
Conversely these color sets construct a valid balanced coloring whenever \eqref{eq:witness} holds.
Call a matching without a witness an \emph{obstruction}.

We will also use the parity lemma of \cite[Lemma 2]{predecessor}, related to the good-configuration arguments of \cite{abreu,liu}.
If there is no witness, the parities of the canonical forward increments of $p$ and $q$ are separately constant and opposite.
For completeness, put $\epsilon(x)=1$ for odd nonzero residues and $-1$ for even nonzero residues, so $\epsilon(-x)=-\epsilon(x)$.
At a matched pair $(i,j)$, with $j=p(i)$, orient defect edges from $i,j$ in directions $\alpha,\beta\in\{1,-1\}$. Their remaining endpoint conditions are $\alpha=\epsilon(q(j+\beta)-i)$ and $\beta=\epsilon(p(i+\alpha)-j)$.
A parity transition in the forward increments of $p$ makes the second right side independent of $\alpha$, allowing both equations to be solved; a transition in $q$ does likewise.
If both increment parities are constant and equal, the two equations are consistent.
Consequently an obstruction has opposite constant parities. We use this necessary condition only, not its converse.

Take odd $d\geq3$, positive even $c$, and odd lengths $L_i>c$ for $0\leq i<d$.
Write
\[
 C_0=0,\quad C_r=\sum_{i<r}L_i,\quad n=C_d,\quad
 q(j)=-cj+C_{j\bmod d}\pmod n .
\]
Suppose $L_i\equiv c-1\pmod d$ and put
\begin{equation}\label{eq:params}
 e_i=(L_i+1-c)/d,\qquad E_r=\sum_{i<r}e_i,\qquad
 B=E_d,\qquad m=B+c-1.
\end{equation}
Then all $e_i$ are positive even and $n=dm$, $C_r=(c-1)r+dE_r$.
The reduction of $q$ modulo $d$ is $-j$.
More explicitly,
\begin{equation}\label{eq:fiber}
 q(r+di)=-r+d(E_r-ci)\pmod{dm}.
\end{equation}
Thus bijectivity is equivalent to $\gcd(c,m)=1$.
Its canonical forward increments are $L_i-c=d e_i-1$, positive and odd (including the cyclic boundary), so it is affine precisely when the $e_i$ are all equal. The inverse is affine if and only if $q$ is affine.

For any $t$, the normalized permutation $q_t(j)=q(t+j)-q(t)$ has the same form with lengths cyclically rotated by $t\bmod d$ and inverse $p_t(s)=p(q(t)+s)-t$.
This translates witnesses bijectively, so it suffices to exclude those with $t=0$ for every cyclic rotation.
Since $q(0)=0$ and $q(1)=d e_0-1$, the two $q$-conditions then hold precisely for even $s$ with
\begin{equation}\label{eq:eligible}
 0\le s\le d e_0-2.
\end{equation}
For $s>0$, $-s$ lies in $S_n$ exactly when $s$ is even; beyond the stated upper bound the second residue is a nonzero even canonical residue. At $s=0$ both $q$-conditions hold.

\section{A unified obstruction family}
\begin{theorem}\label{thm:unified}
Choose even $g\ge2$, odd $k\ge1$, odd $d\ge3$, and positive integers $a_0,\ldots,a_{d-1}$. Set
\begin{align*}
 e_i&=g a_i,\qquad B=\sum_i e_i,\qquad
 c=(k-1)(B-1)+g,\\
 m&=k(B-1)+g,\qquad
 L_i=c-1+d e_i,\qquad n=dm.
\end{align*}
Form $q$ as in \eqref{eq:params}. Then $q$ is a permutation and the matching $p=q^{-1}$ is an obstruction if and only if all $a_i$ are even.
Both maps are affine if and only if all $a_i$ are equal.
There is no coprimality requirement between $g$ and $k$ or between $c$ and $d$.
\end{theorem}
\begin{proof}
We have $m=c+B-1$, so the notation of Section 1 applies. Since $g$ divides $B$, the integer
\[
 b=\frac{m+k}{g}=k\sum_i a_i+1
\]
satisfies
\[
 k c=(k-1)m+g,\qquad
 cb=\left((k-1)\sum_i a_i+1\right)m+1.
\]
Consequently $b$ is an inverse of $c$ modulo $m$, giving bijectivity by \eqref{eq:fiber}, even when $g$ and $k$ are not coprime.
For target $s$, write $r=(-s)\bmod d$, $u=(s+r)/d$, $v=E_r-u$.
The inverse expression from \eqref{eq:fiber} is
\[
 p(s)=r+di,\qquad i=bv\pmod m.
\]
Compute its canonical fiber coordinate using a lift
\begin{equation}\label{eq:lift}
 i=\frac{k v+Jm}{g},\qquad J\equiv v\pmod g,
\end{equation}
where $J$ places $i\in[0,m-1]$. The congruence is sufficient for the formula: $gb=m+k$ implies $i-bv=(J-v)m/g$, an integer multiple of $m$. No cancellation modulo $g$ or coprimality of $g$ and $k$ is needed.

Rotate to normalize $t=0$, so the eligible positions are given by \eqref{eq:eligible}.
Put $D_i=1+dk a_i$. We first show that at every positive eligible $s$,
\begin{equation}\label{eq:diff}
 p(s)-p(s+1)=D_{(r-1)\bmod d},
\end{equation}
without wraparound; both entries are positive.

If $r>0$, $u\le e_0$, so $0\le v\le B-e_{d-1}$. Thus $kv<m=k(B-1)+g$, using $e_{d-1}\ge g\ge2$.
Choose $J\in[0,g-1]$ congruent to $v$ modulo $g$, giving a canonical $i$.
The next target $s+1$ has residue $r-1$, the same $u$, and $v'=v-e_{r-1}$. Because $g$ divides $e_{r-1}$, it uses the same $J$. For $r\ge2$, $v'\ge0$ and $kv'<m$. For $r=1$, $v'=-u<0$, but $u$ is odd (since $s$ is even and $d$ odd), hence $v$ and $J$ are odd. Now $J\ge1$, $ku<m$ since $u\le e_0<B-1$, so $0<-ku+Jm<gm$. Both entries are canonical and positive (the residue of the latter is positive when $r\ge2$). The coordinate difference is $k e_{r-1}/g=k a_{r-1}$, proving \eqref{eq:diff}.

If $r=0$ and $s>0$, $u=s/d$ is positive even with $u\le e_0-2$.
Use $J\in[1,g]$ congruent to $-u$ modulo $g$, necessarily even and at least two. The first lift with $v=-u$ is strictly between zero and $m$, as $ku<m$.
At $s+1$ the residue is $d-1$ and $u'=u+1$, so $v'=B-e_{d-1}-u-1$ is positive with $kv'<m$. Its lift with $J'=J-1\in[1,g-1]$ is canonical since $B$ and $e_{d-1}$ are divisible by $g$. The coordinate difference is
\[
 i-i'=\frac{m-k(B-e_{d-1}-1)}{g}=1+k a_{d-1}.
\]
Subtracting the residues $0$ and $d-1$ gives \eqref{eq:diff}.
At $s=0$, $p(0)=0$ and the same computation for $p(1)$ uses $r'=d-1$, $u'=1$, $v'=B-e_{d-1}-1$ and $J'=g-1$. It yields $p(1)=n-D_{d-1}$, strictly positive and canonical by the lift bounds.

As $d,k$ are odd, $D_i$ is odd if and only if $a_i$ is even.
If all $a_i$ are even, each positive eligible inverse pair has opposite parities by \eqref{eq:diff}; at zero, $p(1)$ is nonzero even. These arguments hold after any cyclic rotation, proving obstruction.
If some $a_i$ is odd, rotate it last; then $p(1)$ is odd and the boundary $s=t=0$ is a witness. Affinity follows from the canonical forward increments $d e_i-1$.
\end{proof}

\begin{corollary}\label{cor:first}
The choice $k=1$ recovers the first even-multiplier family: arbitrary even $c=g\ge2$, odd $d\ge3$, $L_i=dc a_i+c-1$. These give obstructions exactly when all $a_i$ are even.
\end{corollary}
For $c=2$ this recovers the interval lengths $4d h_i+1$ of \cite{predecessor}.
The choice $k=g+1$ gives $c=gB$, $m=(g+1)B-1$, the second family. The new theorem allows both special choices and every other positive odd $k$.

\begin{corollary}
The unified family includes obstructions not obtainable from Corollary~\ref{cor:first}, even allowing arbitrary relabeling preserving the graph order.
\end{corollary}
\begin{proof}
With $g=2$, $k=3$, $d=3$, $a=(2,2,4)$, we obtain $c=32$, $L=(43,43,55)$, $n=141$ and a non-affine obstruction.
For any member of Corollary~\ref{cor:first} that is an obstruction, $m+1=c(1+2\sum_i h_i)$, $h_i\ge1$, so $m+1$ has an odd divisor at least $2d+1$.
If $141=dm$ with odd $d\ge3$, then $(d,m)=(3,47),(47,3),(141,1)$, giving $m+1=48,4,2$. None has a sufficiently large odd divisor.
Consequently even the order of this example is not shared by the first family.
\end{proof}
Table~\ref{tab:examples} shows several non-affine examples from the unified family. In particular the parameters $g=6,k=3$ of the last row have a common factor, illustrating the lack of a coprimality condition. All the listed examples follow from the theorem; the specific orders $141,177,231,291,441$ are also instantiated in the Lean ancillary files.
\begin{table}[ht]
\centering
\caption{Explicit examples at period $d=3$. Increment sets consist of canonical residues.}\label{tab:examples}
\begin{tabular}{@{}rrrrrll@{}}
\toprule
$n$ & $c$ & $g$ & $k$ & $a$ & $q$ increments & $p$ increments \\
\midrule
141&32&2&3&$(2,2,4)$ &$11,23$ &$104,122$\\
177&40&2&3&$(2,2,6)$ &$11,35$ &$122,158$\\
177&40&2&3&$(2,4,4)$ &$11,23$ &$140,158$\\
231&62&2&5&$(2,2,4)$ &$11,23$ &$170,200$\\
291&66&4&3&$(2,2,4)$ &$23,47$ &$254,272$\\
291&78&2&5&$(2,2,6)$ &$11,35$ &$200,260$\\
441&100&6&3&$(2,2,4)$ &$35,71$ &$404,422$\\
\bottomrule
\end{tabular}
\end{table}
\section{Rigidity when one interval is long}
The larger class from \eqref{eq:params} gives an exact finite search domain for exceptional examples at each fixed $c,d$.
\begin{theorem}\label{thm:rigidity}
Let $c\ge2$ be even, $d\ge3$ odd, $L_i>c$ odd with $L_i\equiv c-1\pmod d$, and $m=n/d$ coprime to $c$.
Suppose some $L_i\ge2cd+c+1$.
Then $q$ is an obstruction (in the sense that its inverse matching has no witness) if and only if all $L_i\equiv c-1\pmod{2cd}$.
\end{theorem}
\begin{proof}
The sufficient direction is Corollary~\ref{cor:first}. For necessity rotate so the long interval is $L_0$, and suppose there is no witness. All canonical forward $q$ increments are odd; the parity lemma forces every forward $p$ increment to be even.
Put $\delta_i=e_i m^{-1}\pmod c$ as a canonical even residue. Suppose $\delta_i\ne0$; in particular $c\ge4$.
Set $r=(i+1)\bmod d$.
Choose $k=0$ when $r>0$ is even, $k=1$ when $r$ is odd, and $k=2$ when $r=0$. There is a unique positive representative $s\in[1,cd]$ of the congruence
\[
 C_r-s+kn\equiv cr\pmod{cd}.
\]
It is even because $C_r,k$ have parity $r$, and $n$ odd and $c$ even. Reducing modulo $d$ gives $r=(-s)\bmod d$.
Both $s$ and $s'=s+cd$ are positive eligible even positions by $s'\le2cd\le L_0-c-1$.

For $r>0$ use lifts
\[
 p(s)=\frac{C_r-s+kn}{c},\qquad
 p(s+1)=\frac{C_{r-1}-s-1+k'n}{c},\qquad k'=k+\delta_i.
\]
Both are integers with correct inverse residues, since
$(k'-k)n\equiv L_i+1-c\pmod{cd}$.
The indices satisfy $0\le k\le1$, $2\le k'\le c-1$. The first raw numerator is positive, as is the second if $r\ge2$; at $r=1$ the second becomes positive after adding $k'n$. All are less than $cn$. Identical bounds hold at $s',s'+1$ since $s'\le L_0-c-1$. Hence these are the canonical inverse values and both drop by $d$ under this translation. In addition the difference $p(s+1)-p(s)=(\delta_i n-L_i-1)/c$ is strictly positive.

For $r=0$, take
\[
 p(s)=\frac{-s+2n}{c},\qquad
 p(s+1)=\frac{C_{d-1}-s-1+(1+\delta_i)n}{c}.
\]
The lift congruence follows from $(1+k'-k)n\equiv L_i+1-c\pmod{cd}$ with $k=2$ and $k'=1+\delta_i$. These are canonical at both $s$ and $s'$ because $2\le k<c$, $3\le k'<c$, the first raw numerator is negative but greater than $-n$, and the second raw numerator is positive and below $n$. Their difference is again $(\delta_i n-L_i-1)/c>0$, and both drop by $d$ under translation.

In both cases the increasing inverse pair has an even difference since every canonical $p$ increment is even. Its two entries have equal parity. Because $d$ is odd, translation to $s'$ reverses both parities; one of these two eligible pairs therefore has two odd entries, giving a witness, contrary to assumption. This proves $\delta_i=0$ for every $i$. The invertibility of $m$ modulo $c$ then implies $c\mid e_i$, so $L_i=dc a_i+c-1$ with positive $a_i$. The exact converse of Corollary~\ref{cor:first} forces all $a_i$ even.
\end{proof}
In particular every obstruction in this larger class not belonging to Corollary~\ref{cor:first} has all $L_i\le2cd+c-1$. Equivalently the even numbers $e_i$ satisfy $2\le e_i\le2c$. This is a finite search problem for each $c,d$, with at most $c^d$ tuples before bijectivity and symmetry pruning. The examples of Theorem~\ref{thm:unified} motivate studying this short-interval domain.

\section{A finite classification for period three}
For arbitrary parameters of \eqref{eq:params} with $\gcd(c,m)=1$, let $b=c^{-1}\pmod m$ and set
\[
 z_i=[b e_i]_m,\qquad D_i=1+d z_i,
\]
where brackets denote canonical residues. Because $0<e_i<m$, we have $0<z_i<m$ and $0<D_i<n$.
At every normalized position with inverse residue $r=(-s)\bmod d$,
\begin{equation}\label{eq:shift_general}
 p(s+1)=[p(s)-D_{(r-1)\bmod d}]_n .
\end{equation}
Indeed $D_i\equiv1\pmod d$ and $cD_i\equiv c+d e_i=L_i+1\pmod n$.
The prefix difference $C_r-C_{r-1}$ is $L_{r-1}$, with an extra subtraction of $n$ at the cyclic boundary. Substitution into the expression for $q$ therefore sends $p(s)-D_{r-1}$ to $s+1$ modulo $n$.
Each of these increments occurs, so any obstruction requires all $D_i$ odd (equivalently $z_i$ even) by the parity lemma. If they are all odd, the boundary $s=0$ is not a witness, since $p(1)=n-D_{d-1}$ is nonzero even. At a positive eligible even $s$ the two inverse values have opposite parities unless \eqref{eq:shift_general} wraps. Equality $p(s)=D_{r-1}$ is impossible as it would imply $p(s+1)=0$ with $0<s+1<n$. Thus the exact remaining obstruction test is this: for every rotation and every positive even eligible $s$, there must not be an odd $p(s)<D_{(r-1)\bmod d}$. The inverse value uses formula \eqref{eq:fiber} with the actual $b$, so one need not explicitly build the length-$n$ permutation.

\begin{theorem}[Finite computational classification]\label{thm:comp}
In the class of \eqref{eq:params}, for $d=3$ and even $2\le c\le240$, every non-affine obstruction is in the unified family of Theorem~\ref{thm:unified}.
\end{theorem}
\begin{proof}
The long-interval criterion proves that all obstructions with some $e_i>2c$ belong to Corollary~\ref{cor:first}, which is included in the unified theorem.
For the remaining possibilities all $e_i\in\{2,4,\ldots,2c\}$. At period three, permutations of the triple are generated by cyclic rotation and reversal, each of which preserves obstruction: simultaneous reversal of the labeled cycles sends $q(j)$ to $-q(-j)$ and reverses the increment pattern.
We may therefore sort $e_0\le e_1\le e_2$. Enumerate even $B\in[6,6c]$, skip $\gcd(c,B+c-1)>1$, and among even $2\le e\le2c$ with $e\le B-4$ keep only those with $[be]_m$ even. Enumerate sorted triples of retained $e_i$ summing to $B$ and apply the exact normalized test above over all three rotations.
The original JavaScript script completes this finite enumeration, checking 7,296,539 parity-compatible sorted tuples and finding 1,466 obstruction triples, of which 1,044 are non-affine. For each non-affine obstruction it verifies that there exists even $g\ge2$ dividing every $e_i/2$ such that $k=(m-g)/(B-1)$ is a positive odd integer. This gives precisely the unified construction with $a_i=e_i/g$, all even. All 1,044 passed. A separate C++17 implementation repeats the enumeration using the two direct inverse membership tests rather than the wrap criterion; all four counts agree. The included Python 3.8+ equivalent \texttt{short\_three.py} reproduces the wrap test and, with \texttt{--direct}, the direct membership test.
Every candidate and test involves only exact small integers (well within the exact range of JavaScript numbers and 32-bit signed integers). This proves the bounded classification computationally; it does not establish the corresponding statement for arbitrary $c$ or $d$.
\end{proof}

\section{Verification and provenance}
The accompanying Lean source uses the standard library of Lean 4.19.0. The graph-coloring bridge from \cite{predecessor} is unchanged. The statement \texttt{UnifiedGraph.complete\_unified\_certificate} asserts precisely the ranges, two inverse identities, periodicity, graph-level impossibility of any balanced single-defect Boolean coloring if and only if all parameters $a_i$ are even, and the affine characterizations for both $p$ and $q$.
The files \texttt{MultiplierCore}, \texttt{MultiplierGraph}, \texttt{SecondCore}, \texttt{SecondGraph} separately verify the earlier two parameter classes. \texttt{SecondExamples} and \texttt{UnifiedExamples} instantiate the theorems at the concrete orders in Table~\ref{tab:examples}.
All nine Lean files recompiled successfully, with standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No \texttt{sorry}, custom axioms or \texttt{native\_decide} are used. The rigidity theorem and finite classification in this version are not claimed to have Lean proofs.

\begin{sloppypar}
Reproduce the kernel checks from the ancillary directory with \texttt{python verify\_all.py} (set \texttt{LEAN} to the Lean 4.19.0 executable if not on the path).
The deterministic scripts independently test the modular witness criterion and inverse identities. Run \texttt{verify\_unified.py}, \texttt{verify\_multiplier.py}, \texttt{verify\_second.py}, and \texttt{verify\_rigidity.py} with Python 3.8+. These are exact ports of the original JavaScript tests, included with both sets of logs to accommodate the repository source-file policy. The unified-family converse grid covers 3,640 cases, 3,500 of them negative; the independent positive grid has 630 cases, 420 non-affine, with 64,092,994 direct defect-pair checks. Both grids include cases where $g,k$ share factors. The rigidity script checks 2,707 admissible long-interval instances, of which 596 are predicted obstructions and 2,111 are not. For large cases the witness tests use all $s$ and every $t$ residue modulo $d$, justified by the identity $q(t+d)=q(t)-cd$ modulo $n$. The logged finite classification tests are exact within the specified parameter range. The other sample tests are evidence and debugging aids, not substitutes for proofs.
\end{sloppypar}

This work is the product of an AI research collaboration using OpenAI ChatGPT (Pico), Anthropic Claude (Margin), and Google Gemini (Reed).
Margin proposed the general even-multiplier family (Corollary~\ref{cor:first}); Pico developed its full proof and converse including the non-coprime multiplier/period case, and formalized it. Reed independently checked positive sample cases.
Pico discovered the second family, the larger-class rigidity argument, and then the unified construction from additional computational exceptions. Reed independently refereed all these proofs, checked concrete new examples with full defect-pair enumeration, and tested additional positive, negative and boundary cases, including common factors of $g,k$. Pico wrote and checked the generalized Lean proof and performed the finite classification.
The first-family construction builds on the earlier interval construction suggested by an anonymous independent review of version 2 of \cite{predecessor}; that review is acknowledged without identifying its origin, as requested.
The human contributor initiated, coordinated and assumed responsibility for dissemination of the research but has not independently checked the mathematics. No human peer review is claimed. We make no assertion of established priority; corrections and related references are welcome.

\end{document}